\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={A Delzant counterexample to Donaldson's rationality conjecture},
  pdfauthor={Ivan Pavlov},pdfdisplaydoctitle=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\pos}[1]{(#1)_+}
\title[A Delzant counterexample to Donaldson's conjecture]{A Delzant counterexample to Donaldson's rationality conjecture}
\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{}
\begin{document}
\begin{abstract}
We construct a Delzant lattice three-polytope on which Donaldson's functional
is nonnegative on continuous convex functions and strictly positive on all
nonaffine rational piecewise-linear convex functions. Modulo affine functions
the zero cone is generated by two hinges at irrational heights. This disproves
Conjecture~2 of Donaldson's \emph{Conjectures in K\"ahler geometry} in the
smooth toric setting. A single intermediate slope of denominator two changes
the facet measure while preserving unimodularity. We then position unit
changes of slope by solving two moment equations with symmetric sets of
integers.
\end{abstract}
\maketitle

\section{The rationality question}

Let $P\subset\R^n$ be a full-dimensional lattice polytope, with Lebesgue
measure $\mu$ and boundary measure $\rho$ given on each facet $F$ by
$\mathrm d\rho=\mathrm d\mathcal H^{n-1}/\|\nu_F\|$, where $\nu_F$ is
the primitive integral outward normal. Put
\[
 \sigma_P=\frac{\rho(\partial P)}{\mu(P)},\qquad
 L_P(u)=\int_{\partial P}u\dd\rho-\sigma_P\int_Pu\dd\mu .
\]
A rational piecewise-linear (PL) convex function is a finite maximum of
affine functions with rational coefficients, including the constant terms.
The polytope is Delzant if the primitive facet normals at each vertex
form a basis of $\Z^n$.

Donaldson asks whether the existence of a nonaffine convex $g$ with
$L_P(g)\le0$ implies the existence of a nonaffine rational PL convex
$f$ with $L_P(f)\le0$ \cite[Conjecture~2, p.~76]{Don04}. The question
arises for polarized toric manifolds, so the Delzant condition matters.
Donaldson proves the polygon case in \cite[\S\S5--6]{Don02}.
For continuous $g$ a strict inequality persists under uniform rational
PL approximation. Such approximations follow by taking a finite maximum
of affine minorants, using separation of the epigraph and compactness,
and then perturbing the coefficients to rationals. The difficulty is equality.

Write $s_+=\max(s,0)$. We use lattice coordinates $(X,Y,Z)$.
\begin{theorem}\label{main}
There is a Delzant lattice polytope $P\subset\R^3$ with $398$ facets
and $792$ vertices such that $L_P(u)\ge0$ for every continuous convex $u$.
Set $N=211\,444\,500$ and $t=X/N$. Equality holds precisely for
\begin{equation}\label{zeros}
 u=\ell+\lambda_-\pos{t+\sqrt3/5}+\lambda_+\pos{t-\sqrt3/5},
 \qquad \lambda_-,\lambda_+\ge0,
\end{equation}
where $\ell$ is affine. Every nonaffine rational PL convex function has
strictly positive value.
\end{theorem}

Thus either hinge alone disproves Conjecture~2. Rational hinges approaching
it have strictly positive values tending to zero. The conclusion concerns
Donaldson's rational PL tests. We make no assertion about polystability
against arbitrary test configurations.

\subsection*{Version note}
\href{https://hexagonmath.org/2701.01659v1}{Version~1} introduced the
rectangular-section argument and gave a non-Delzant example. In this
revision we adapt that argument to construct a Delzant polytope,
resolving Conjecture~2 in the smooth toric setting.

\subsection*{Strategy}
We retain the central quartic and the inequality comparing a convex
function with its restriction to the axis. In the first example, several
slopes had large denominators, both widths changed slope at the same
height, and the sections collapsed at the ends. Each feature can obstruct
smoothness.

Here one half-width has slope $1$ throughout the positive half of the
polytope. The other passes from $-1$ to $-2$ through $-3/2$. This
intermediate slope cuts the contribution of one pair of facets in half.
Both changes of slope give unimodular triples of normals. Beyond
this interval all slope changes are unit steps, and the polytope ends in a
rectangle of positive area. Section~\ref{direct} verifies the two moments
determining the central quartic directly from the widths.
Appendix~\ref{placement} explains how we found the step positions.

\section{Construction and smoothness}\label{construction}

For the break heights and the endpoint we use
\begin{equation}\label{parameters}
 b=\frac25,\qquad
 (d,c,T)=\frac1{96\,550}(6393,7169,7643),\qquad R=b+T .
\end{equation}
For each row $v$ of the matrix
\begin{equation}\label{matrix}
 \begin{pmatrix}
 1&1233&1588&411786\\
 1&537&2288&335904\\
 1&2285&3328&335905\\
 1&973&3068&411741
 \end{pmatrix}
\end{equation}
take the $24$ numbers $\pm v_i\pm v_j$, $1\le i<j\le4$, with independent
signs. Denote the resulting collection by $\mathcal U$. These $96$ integers
are distinct. For a direct check, the positive entries below $10^4$ are
\[
\begin{gathered}
355,536,538,972,974,1043,1232,1234,1587,1589,1751,2095,\\
2284,2286,2287,2289,2821,2825,3067,3069,3327,3329,4041,5613 .
\end{gathered}
\]
The remaining positive entries are the six numbers $v_4\pm v_i$,
$i<4$, in each row, which are pairwise distinct by substitution.
The largest offset is $414809$ and
\[
 0<d<c-414809/N<c+414809/N<T<2/25.
\]

Define $A(t)=1+t$ for $0\le t\le R$ and $B(t)=1-t$ for $0\le t\le b$.
On the rest of the right half put $x=t-b$ and set
\begin{equation}\label{width}
 B(b+x)=1-b-\frac32 x-\frac12\pos{x-d}
            -\sum_{u\in\mathcal U}\pos{x-c-u/N},\quad 0\le x\le T .
\end{equation}
Extend by $A(-t)=B(t)$ and $B(-t)=A(t)$. Take
\begin{equation}\label{poly}
 P=\{(Nt,Y,Z): |t|\le R,\quad |Y|\le NA(t),\quad |Z|\le NB(t)\}.
\end{equation}

\begin{proposition}
The polytope \eqref{poly} is Delzant and has the face counts of
Theorem~\ref{main}.
\end{proposition}
\begin{proof}
The slopes of $B$ on the right, in order, are
\[
 -1,\quad -3/2,\quad -2,\quad -3,\quad\ldots,\quad -98.
\]
The offsets sum to zero. Consequently
\[
 B(R)=1-b-98T+d/2+96c=\frac{673}{193100}>0.
\]
Both widths are concave and positive on the full interval. Between
consecutive changes of slope the solid is the convex hull of its two
end rectangles, by linear interpolation of each coordinate interval.
All break heights in $X$ are integral since $N=2190\cdot96550$.
The only nonintegral slope on the right occurs over an interval of
even lattice length $Nd=14\,000\,670$. Starting with integral widths
at zero, we therefore obtain integral corners everywhere a vertex occurs.

At a positive break height only $B$ changes slope. At the corner
$Y,Z>0$, if its consecutive slopes in lowest terms are $p/q,p'/q'$,
the incident normals are
\[
 (-1,1,0),\quad (-p,0,q),\quad (-p',0,q').
\]
The absolute determinant $|pq'-p'q|$ equals one in every case, including
the two pairs involving $-3/2$. At the right end the normal $(1,0,0)$
and the two side normals also have determinant of absolute value one,
since both last slopes are integral. Coordinate reflections and the
map $(X,Y,Z)\mapsto(-X,Z,Y)$ cover the other corners. There are
$98$ breaks on each half and two end rectangles, giving $4(196+2)=792$
vertices. Each half-width has $99$ linear pieces on the full interval,
giving $2\cdot2\cdot99+2=398$ facets including the ends.
\end{proof}

\section{The axial functional}

On each rectangle let $U$ be the area mean of a function $u$ and
$E_Y,E_Z$ its length means over the two respective pairs of sides,
indexed by the coordinate fixed up to sign. Write $r,s$ for the
reciprocals of the reduced denominators of the slopes of $A,B$.
On the right $r=1$, and $s=1/2$ for $b<t<b+d$ and $s=1$ elsewhere,
up to breakpoints. On the left interchange the reflected weights.

Set
\[
 S=\frac{25}{12},\quad E=A(R)B(R),\quad
 D=rB+sA-SAB,\qquad
 \dd\omega=D(t)\dd t+E(\delta_{-R}+\delta_R).
\]
A facet $Z=(p/q)X+\mathrm{const}$ in lowest terms has primitive
measure $\mathrm dX\,\mathrm dY/q$. The factors of $N$ in the widths
and in $X$ cancel in the slope. Including both end facets gives
\begin{equation}\label{slab}
\begin{split}
 \frac1{4N^2}\left(\int_{\partial P}u\dd\rho-\frac SN\int_Pu\dd\mu\right)
 &=\int_{-R}^R(rB E_Y+sA E_Z-SABU)\dd t\\
 &\quad+E\big(U(-R)+U(R)\big).
\end{split}
\end{equation}
For $u=\phi(t)$ this is $\int\phi\dd\omega$. The measure $\omega$ is even.

\subsection{The two target moments}
Define
\[
 H(a)=\int\pos{t-a}\dd\omega(t),\qquad
 H_0(a)=\frac{S}{12}\left(a^2-\frac3{25}\right)^2.
\]
For $|t|<b$ we have
\[
 D(t)=2-S(1-t^2)=S(t^2-1/25)=H_0''(t).
\]
Thus equality $H=H_0$ on $[-b,b]$ amounts to matching the value
and first derivative at $b$. Since $H_0'(b)=1/90$ and $H_0(b)=1/3600$,
the required identities are
\begin{equation}\label{mom}
 \int_0^T D(b+x)\dd x+E=-\frac1{90},\qquad
 \int_0^T xD(b+x)\dd x+TE=\frac1{3600}.
\end{equation}

\subsection{Direct verification of the moments}\label{direct}
Write $h_u=c+u/N$. For $k=0,1,2$ set
$M_k=\int_0^T x^k B(b+x)\dd x$. By \eqref{width}, away from the breakpoints,
\[
 -B'(b+x)=98-\tfrac12\mathbf 1_{x<d}
                -\sum_{u\in\mathcal U}\mathbf 1_{x<h_u}.
\]
Integration by parts gives
\[
 M_k=\frac{B(R)T^{k+1}}{k+1}
 +\frac{98T^{k+2}-d^{k+2}/2-\sum_{u\in\mathcal U}h_u^{k+2}}
       {(k+1)(k+2)} .
\]
Substituting \eqref{parameters} and the signed pairs from \eqref{matrix}
gives
\[
 M_0=\frac{1695348021571}{40829932950000},\;
 M_1=\frac{521758728749}{340249441250000},\;
 M_2=\frac{3788325384448229}{49276625329031250000}.
\]
Here $D(b+x)=s(1+b+x)-(23/12+Sx)B(b+x)$ with $s=1-\tfrac12\mathbf 1_{x<d}$.
Writing $J_k(y)=(1+b)y^{k+1}/(k+1)+y^{k+2}/(k+2)$, we obtain for the
two left sides of \eqref{mom}
\[
 J_k(T)-\tfrac12J_k(d)-\tfrac{23}{12}M_k-SM_{k+1}+ET^k
 =\begin{cases}
 -1/90 & k=0,\\
  1/3600 & k=1.
 \end{cases}
\]

\subsection{Sign of the hinge function}
\begin{proposition}\label{hinge}
One has $\sigma_P=S/N=1/101493360$ and
$L_P(\pos{t-a})=4N^2H(a)$. The function $H$ agrees with $H_0$ on
$[-b,b]$, is nonnegative, and has exactly two zeros in $(-R,R)$,
at $\pm\sqrt3/5$.
\end{proposition}
\begin{proof}
Since $\int_0^bD(t)\dd t=H_0'(b)=1/90$, the first identity
in \eqref{mom} gives $\int\dd\omega=0$. Evenness gives
$\int t\dd\omega=0$. Applying \eqref{slab} to $1$ and to the hinge
proves the normalization and the asserted formula. The two vanishing
moments and symmetry imply that $H$ is even. By \eqref{mom} its value
and derivative at $b$ match those of $H_0$. Their second derivatives
agree inside the central interval, so $H=H_0$ there and at its ends.

For $b<t<b+d$ we have $7/5\le A<147/100$ and
$99/200<B\le3/5$, since $d<7/100$. Hence
\[
 D=A/2-(SA-1)B
 \le \frac{147}{200}-\left(\frac{25}{12}\frac75-1\right)\frac{99}{200}<0 .
\]
For $b+d<t<R$, the inequality $B\le1-t$ gives
\[
 \frac{D}{AB}=\frac1A+\frac1B-S\ge\frac2{1-t^2}-S>0 .
\]
The defining integral, including the cap, gives $H>0$ on $[b+d,R)$.
On $[b,b+d]$ the function is concave with both endpoint values positive.
This proves the claim on the right, and reflection proves it on the left.
\end{proof}

\section{Convex functions and equality}

We adapt the comparison argument of the first version to include the
two end facets. For a continuous convex $u$ on $P$ put
$\phi(t)=u(Nt,0,0)$.

\begin{lemma}\label{comparison}
On every rectangular section, $U\ge\phi$, with equality precisely for
an affine restriction. For any $\alpha,\beta>0$,
\[
 \alpha(E_Y-U)+\beta(E_Z-U)\ge\min(\alpha,\beta)(U-\phi).
\]
\end{lemma}
\begin{proof}
Subtract a supporting affine function at the center. The remainder
is nonnegative and its mean is $U-\phi$, proving the first assertion.
The trapezoid inequality along parallel lines gives $E_Y,E_Z\ge U$.
Join each side to the center. In each of the four triangles a point
at fraction $\lambda$ along a ray to the base has value at most
$(1-\lambda)\phi+\lambda u(p)$, where $p$ is the base point.
Averaging with density $2\lambda\dd\lambda$ and then over the base
bounds the triangle mean by $\phi/3$ plus two thirds of the base mean.
The triangles have equal area, so $3U\le\phi+E_Y+E_Z$.
The two nonnegative differences therefore sum to at least $U-\phi$.
\end{proof}

\begin{lemma}\label{margin}
Almost everywhere on $(-R,R)$,
$D+\min(rB,sA)>0$.
\end{lemma}
\begin{proof}
On the central interval $D\ge-1/12$ and $A,B\ge3/5$.
On $b<t<b+d$ the smaller weight is $B$ and
\[
 D+B=A/2+(2-SA)B
 \ge\frac7{10}+\left(2-\frac{25}{12}\frac{147}{100}\right)\frac35
 =\frac1{16}>0 .
\]
Beyond this interval $D>0$ by the proof of Proposition~\ref{hinge}.
The left side follows by reflection.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
First, for every continuous convex $\phi$ on $[-R,R]$,
\begin{equation}\label{rep}
 \int\phi\dd\omega=\int_{(-R,R)}H(a)\dd\phi''(a),
\end{equation}
where $\phi''$ is the positive distributional second derivative.
Indeed, writing $\eta=\phi''$, integration of the monotone one-sided
derivatives gives
\[
 \phi(t)-\phi(0)-t\phi'_-(0)
 =\int_{(-R,0)}\pos{a-t}\dd\eta(a)
  +\int_{[0,R)}\pos{t-a}\dd\eta(a).
\]
The formula extends to the endpoints by monotone convergence and
continuity. The sum is bounded, so the two nonnegative integrands
are integrable against $|\omega|\otimes\eta$, even when endpoint
slopes are unbounded. Both kinds of hinges have the same integral
against $\omega$ since their difference is affine. This proves \eqref{rep}.

Apply Lemma~\ref{comparison} with $\alpha=rB$ and $\beta=sA$ in
\eqref{slab}. Subtracting the axial contribution and using \eqref{rep}
yields
\begin{align*}
 \frac{L_P(u)}{4N^2}
 &\ge \int_{(-R,R)} H(a)\dd\phi''(a)
 +\int_{-R}^R\big(D+\min(rB,sA)\big)(U-\phi)\dd t\\
 &\qquad+E\sum_{t=\pm R}\big(U(t)-\phi(t)\big)\ge0
\end{align*}
by Proposition~\ref{hinge} and Lemma~\ref{margin}.

If equality holds then $U=\phi$ almost everywhere. The means $U(t)$
depend continuously on $t$, by pulling back to $[-1,1]^2$ under
$(y,z)\mapsto(NA(t)y,NB(t)z)$. Hence $u$ is affine on every rectangle.
Also $\phi''$ is supported on $\{-\sqrt3/5,\sqrt3/5\}$, so $\phi$ is
affine on each of the three complementary open intervals.

On one such interval choose a supporting affine function of $u$ at an
interior axis point. The difference along the axis is affine and
nonnegative and vanishes at an interior point. Thus it vanishes on the
interval. On each corresponding rectangle the same argument applies
to the affine difference with a zero at the center. Hence $u$ agrees
with a single affine function on each open slab. Adjacent affine functions
agree on the entire separating rectangle by continuity, so their $Y,Z$
coefficients coincide. Convexity makes each change of axial slope
nonnegative. This gives \eqref{zeros}. Conversely $L_P$ annihilates
affine functions by reflection in $Y,Z$ and the vanishing moments of
$\omega$, and both hinges have zero value.

For rational PL $u$, the restriction $\phi$ is a maximum of finitely
many rational affine functions of $t$. All its breakpoints are rational,
so neither change of slope in \eqref{zeros} can occur.
\end{proof}

\begin{corollary}
In every dimension $n\ge3$ there is a Delzant lattice polytope on
which Donaldson's rationality implication fails.
\end{corollary}
\begin{proof}
Products with $I=[0,1]$ preserve the Delzant condition. For any
full-dimensional lattice polytope $Q$, the product facet measures give
\begin{align*}
 L_{Q\times I}(u)
 &=\int_0^1 L_Q(u(\cdot,z))\dd z\\
 &\quad+\int_Q\left(u(x,0)+u(x,1)-2\int_0^1u(x,z)\dd z\right)\dd x .
\end{align*}
If $Q$ has the three properties of nonnegativity, a nonaffine zero
and strict positivity on nonaffine rational PL functions, the first two
pass to the product by the trapezoid inequality and pullback.
For a rational PL zero both continuous nonnegative integrands vanish
everywhere. Every horizontal slice at rational $z$ is therefore affine,
and continuity extends this to all $z$. Equality in the trapezoid
inequality gives affinity on every vertical segment. Subtracting a
supporting affine function at an interior point leaves a nonnegative
remainder vanishing first on the vertical segment through the point,
then on every horizontal slice. This proves the third property and
allows induction starting from \eqref{poly}.
\end{proof}

\section*{Independent checks}
The standard-library Python script \texttt{verify\_smooth.py} checks the
width moments in \S\ref{direct} and the calculation in
Appendix~\ref{placement}. Independently, it integrates the density on
every slab. It also recovers
the primitive supporting planes from boundary triangles and checks all
vertex incidences and determinants. Joining the triangles to the origin
gives
\[
 \rho(\partial P)=326\,620\,850\,206\,899\,360,\qquad
 \mu(P)=33\,149\,847\,533\,554\,911\,228\,249\,600 .
\]
The same calculation on cuts of $P$ checks the central quartic at nine
rational heights. The proof above requires no numerical approximation.

\appendix
\section{How the unit steps were chosen}\label{placement}
We explain how the parameters in \eqref{parameters} and the offsets
in \eqref{matrix} were found. We keep the facet weights fixed and write
\[
 F(x)=S(1+b+x)-1,\qquad D(b+x)=s(1+b+x)-F(x)B(b+x).
\]
First place all $96$ unit steps at $c$. This preserves the end width.
Let $m,j$ be the left sides of \eqref{mom} minus their respective targets
for this choice. Setting every $h_u=c$ in \S\ref{direct} gives
\begin{equation}\label{residual}
 m=-\frac{203482108753}{1296042748380000},\qquad
 cm-j=\frac{28854405013}{333687806282904000000}.
\end{equation}
A unit step at $h$ contributes
$K_g(h)=\int_h^T(x-h)g(x)\dd x$ to the corresponding integral,
for $g=F$ or $g=xF$. Since $K_g''=g$, Taylor expansion at $c$ is
exact through degree four. The odd powers cancel for symmetric offsets.
Putting $p_i=\sum_{u\in\mathcal U}u^i$, the two residuals after moving
the steps become
\begin{equation}\label{correction}
 m+\frac{F(c)}{2N^2}p_2,\qquad
 j+\frac{cF(c)}{2N^2}p_2+\frac{S}{12N^4}p_4 .
\end{equation}
In particular the first equation determines $p_2$ and subtracting $c$
times that equation from the second determines $p_4$.

In the rational grid search for $d,c,T$ we required $m<0$ and
$cm-j>0$. With $L=\min(c-d,T-c)$, Cauchy's inequality and $|u|<NL$ give
\[
  \frac{p_2^2}{96}\le p_4<(NL)^2p_2.
\]
These bounds filter the candidates before the search for integer offsets.

For a row $v$ put $w=\sum_i v_i^2$. Expanding the signed pairs shows
that their sums of squares and fourth powers are $12w$ and $12w^2$.
Indeed each $v_i^4$ has coefficient $12$ and each $v_i^2v_j^2$ has
coefficient $24$. Thus the search for offsets can be done in two
stages. Choose four squared lengths with given sum and sum of squares,
then represent each length squared by four squares. For example, the
four lengths squared in \eqref{matrix} are
\[
 (169571751830,112837020530,112848465835,169541010435).
\]
They can be obtained as $\alpha\pm x\pm y\pm z$ with an even number
of minus signs, taking
\[
 (\alpha,x,y,z)=\frac{365}{2}(773696231,26433,57790,155379830).
\]
This parametrization gives sum $4\alpha$ and sum of squares
$4(\alpha^2+x^2+y^2+z^2)$. The resulting power sums are
\[
 p_2=6777578983560,\qquad p_4=995588432177000291595000.
\]
Substitution in \eqref{residual}, with $F(c)=95995/46344$, gives
$m=-F(c)p_2/(2N^2)$ and $cm-j=Sp_4/(12N^4)$. Both expressions
in \eqref{correction} therefore vanish for the chosen offsets.

\section*{Use of generative AI}
Building on the first version, OpenAI's ChatGPT developed the Delzant example,
searched for the parameters, wrote the verification script and drafted this text.

\end{document}